\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage[margin=29mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{enumitem,tikz,needspace}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,bookmarksdepth=2,
 pdfdisplaydoctitle,
 pdftitle={A Four-Edge Reduction of the Weinstein Conjecture for Strongly Fillable Contact Five-Manifolds},
 pdfsubject={Periodic Reeb orbits on strongly fillable contact five-manifolds},
 pdfauthor={Wolfgang Schmaltz}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate,1]{label=\textup{(\roman*)},ref=\textup{(\roman*)},leftmargin=*,itemsep=3pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Open Problem}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\inj}{inj}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Hofer}[1]{\lVert #1\rVert_{\mathrm H}}
\title[A four-edge reduction in dimension five]{A Four-Edge Reduction of the\\
Weinstein Conjecture for Strongly Fillable\\
Contact Five-Manifolds}
\author[W. Schmaltz]{Wolfgang Schmaltz}
\date{21 December 2026}
\begin{document}
\begin{abstract}
Let $S_\alpha$ be the least Reeb period of a prescribed contact form
on a closed strongly fillable five-manifold, with $S_\alpha=+\infty$
if there is no closed orbit. A rectangle of radial width $w$ and time height
$h$ determines four Lagrangian faces in the signed product of two
completed fillings. For $h<S_\alpha$ their displacement energy is
$wh$, and every Hamiltonian motion of cost at most $wh$ has a return. At fixed
width the supremum of these energies over embedded heights is
$wS_\alpha$.

For a sequence of motions with fixed shift $d>0$,
heights $0<h_j<d$, costs at most $w_jh_j$ and endpoint errors tending
uniformly to zero on all eligible inputs, a strict one-sided estimate
near the initial time face implies $S_\alpha\le d+\liminf_j h_j\le 2d$.
The bound is sharp.

For a general prescribed form it remains open to construct, without
assuming a periodic orbit, either a motion displacing the four faces
at cost at most $wh$ for some rectangle or a sequence satisfying this
fixed-shift criterion. The first alternative fails for the flat unit
cosphere of the three-torus.
\end{abstract}
\maketitle
\tableofcontents

\section{Motivation}\label{sec:motivation}
Let $(Y,\xi)$ be a closed connected cooriented contact manifold of
dimension five admitting a strong symplectic filling. Fix a positive
contact form $\alpha$ with $\ker\alpha=\xi$. The Reeb field $R$ and
its flow $\phi^s$ are determined by
\[
             \alpha(R)=1,\qquad \iota_R\dd\alpha=0,\qquad
             \frac{\dd}{\dd s}\phi^s=R\circ\phi^s .
\]
The question is whether $\phi^T y=y$ for some $y\in Y$ and $T>0$.
There is no restriction on the free homotopy class. Put
\[
 S_\alpha=\inf\{T>0:\ \phi^T y=y\text{ for some }y\in Y\},
 \qquad \inf\varnothing=+\infty .
\]
A finite cover by smaller flow boxes gives a uniform lower bound on
positive return times. If $S_\alpha$ is finite, compactness of $Y$
and continuity of the flow show that it is attained.

A sequence of near returns yields a periodic orbit provided the
times lie in a compact subinterval of $(0,\infty)$. Recurrence by
itself gives no upper bound on the times. To obtain such a bound,
consider an ordered pair $(y,\phi^s y)$ and prescribe the interval
$c\le s\le c+h$. Suppose that, after a motion, the resulting pair
$(u,v)$ satisfies
\begin{equation}\label{eq:readings}
                v=\phi^{s'}u=\phi^{s+d}u,\qquad
                c\le s'\le c+h .
\end{equation}
The first equality expresses a return to the family of pairs. The
second prescribes an increase in their separation. If $d>h$, then
\begin{equation}\label{eq:positive}
         \phi^{d+s-s'}v=v,\qquad 0<d-h\le d+s-s'\le d+h .
\end{equation}
The points $y$ and $u$ may be unrelated. What matters is that
both expressions for $v$ use the same $u$.

Adding a radial interval gives a rectangle. Its four edges define
the faces on which we measure the cost of a Hamiltonian motion.
Theorem~\ref{th:threshold} gives the sharp cost threshold for a
return. Theorem~\ref{th:shift} gives a period bound for a
sequence of approximate shifts with $d$ fixed.

\smallskip
\noindent\textbf{The open step.}
The identity motion costs zero and returns every label to itself,
yielding only $s-s'=0$. Theorem~\ref{th:reduction} deduces a
periodic orbit from either construction in Problem~\ref{prob:selection}.
We do not know how to produce such motions for an arbitrary
prescribed form without using a periodic orbit as input. Thus the
reduction leaves the conjecture unresolved in this generality.

\section{Proof sketch}\label{sec:sketch}
Give the first of two completed fillings the opposite symplectic
sign and use $\alpha$ on both ends. The map
\[
    j(r,s,y)=\big((r,y),(r,\phi^s y)\big)
\]
pulls the difference of the end primitives back to $r\,\dd s$.
Thus the pulled-back two-form is $\dd r\wedge\dd s$, with kernel
$TY$. The first factor determines $r,y$, so any failure of
injectivity gives a period at most $h$.

For an embedded rectangle, smooth the boundary from the inside.
Lemma~\ref{lem:disk} bounds the displacement energy of each
smoothing below by its enclosed area. Passing to the limit gives
the lower bound $wh$. Once the accumulated cost reaches $wh$, a
remaining interval of zero oscillation can only reparametrize the
faces. A displacer attaining $wh$ could therefore be stopped
slightly earlier, contradicting the bound. Radial translation
approaches the infimum, but its cost $(w+\rho)h$ exceeds the
budget in Problem~\ref{prob:selection}\textup{(i)} for every
$\rho>0$.

For an approximate shift the return time
\[
             T=d+s-s'=(d-h)+(s-c)+(c+h-s')
\]
could tend to zero. All three terms are nonnegative. For a short
return the Reeb component of the endpoint error in an adapted
metric equals $T$. A strict one-sided estimate near the initial
edge excludes such returns. Compactness then supplies a positive
limiting period. In Problem~\ref{prob:selection}\textup{(ii)} the
same motions must meet the cost and endpoint bounds as the error
tends to zero with $d$ fixed.

For nonexact fillings, holomorphic spheres can bubble off the disks
in Lemma~\ref{lem:disk}. Appendix~\ref{sec:analytic} uses split
almost complex structures. In each six-dimensional factor, simple
spheres of Chern number zero are generically isolated. The
incidence problem for their images and the one-parameter family
of disks then has negative expected dimension.

\Needspace{6\baselineskip}
\section{Context}\label{sec:context}
Where the bibliography gives an arXiv version, theorem and section
numbers in citations refer to that version.

\subsection{Existence for a prescribed form}
The question arose from the results of Rabinowitz \cite{Rabinowitz}
and Weinstein \cite{WeinsteinConvex} on Hamiltonian hypersurfaces
and the formulation in \cite{Weinstein}. Viterbo \cite{Viterbo}
proved the contact type case in Euclidean space. In dimension three,
Hofer \cite{HoferReeb} developed the holomorphic curve approach in
symplectizations and Taubes \cite{Taubes} proved existence for
every contact form on a closed three-manifold. For contact conventions
and the distinctions between filling conditions see \cite{Geiges,MNW}.

In dimension five it matters which side of a hypersurface carries
the auxiliary geometry. Hofer and Viterbo \cite{HV} used holomorphic
spheres in the ambient manifold. The Gromov--Witten criteria of
Liu and Tian \cite{LT} and Lu \cite{Lu,LuCapacity}, together with
Wendl's separation theorem \cite[Corollary~1.2]{WendlUni}, give
existence for contact type hypersurfaces in closed symplectically
uniruled manifolds. Geiges and Zehmisch \cite[\S2]{GZ} obtain
null-homologous links of orbits on the \emph{concave} boundary of
suitable cobordisms. Here $Y$ is the \emph{convex} boundary of a
strong filling. A single orbit in any free homotopy class suffices.

Several criteria use the contact topology of $Y$. D\"orner, Geiges
and Zehmisch \cite[Theorem~1]{DGZ} treat open books whose binding
embeds as a hypersurface of restricted contact type in a subcritical
Stein manifold. Acu \cite{Acu} treats iterated planar open books.
After subcritical contact surgery in dimension five, a belt sphere
which is not null-homotopic suffices for a contractible orbit
\cite[Theorem~1.4(2)]{GNW}. For a criterion involving a plastikstufe
see \cite{AH}. In the language of contact orderability
\cite{Order}, a positive loop of contactomorphisms gives a periodic
orbit for every supporting form \cite[Theorem~1.1]{AFM}. Quantitative
bounds from such loops are studied in \cite{AFMSystolic}.
Problem~\ref{prob:selection} presupposes none of these additional
structures.

\subsection{Why the bound on time matters}
The contact form induced by a filling can differ from
$\alpha$. Section~\ref{sec:geometry} realizes $\alpha$ in the completed
end. A separate distinction arises in closing problems. Irie
\cite{IrieDense} proved density of periodic orbits for generic
contact forms in dimension three. For the strong closing property
and its higher-dimensional instances, including ellipsoids, see
\cite{CDPT,Irie}. A sequence of periodic orbits for forms converging
smoothly to $\alpha$ would suffice here if their periods were uniformly
bounded above, since the flow box lower bound persists. Trapping
alone gives no such control, as the noncompact Reeb examples of
\cite{GRZtrap} and the related Hamiltonian plugs of \cite{GRZplug}
illustrate. The motions in Section~\ref{sec:positive} leave the
Reeb flow fixed and bound the time difference before passage to a limit.

\subsection{The contact product and the diagonal}
The construction has a description in terms of a single Legendrian
submanifold. On $\Sigma=Y\times Y\times\R_\tau$ put
\[
 \beta=\alpha_1-e^\tau\alpha_0,\qquad
 \Delta=\{(y,y,0):y\in Y\},
\]
where $\alpha_i$ is pulled back from the $i$th factor, numbered
from zero. The change of variables $r_1=r$, $r_0=re^\tau$ identifies
$r\beta$ with $-r_0\alpha_0+r_1\alpha_1$ on the product of the
two symplectizations. Its differential is symplectic. Thus $\beta$
is contact, $\Delta$ is Legendrian, and the Reeb field of $\beta$
is $(0,R,0)$. A Reeb chord from $\Delta$ to itself of duration $T>0$
is precisely a periodic traversal of $\alpha$ of duration $T$.

This is the graph description underlying Sandon's translated points
\cite{Sandon}. Chantraine, Colin and Dimitroglou Rizell
\cite[\S2.4]{CCDR} describe the diagonal correspondence with a
different normalization. For a contactomorphism $\psi$ with
$\psi^*\alpha=e^f\alpha$, the graph $(y,\psi(y),f(y))$ is Legendrian.
Its intersection with the time-$t$ translate of $\Delta$ is exactly
a pair $(y,t)$ with $\psi(y)=\phi^t y$ and $f(y)=0$. Two distinct
times at the \emph{same} point give a period.

Albers and Merry \cite[Theorem~1.4]{AM} obtain translated points
using nonvanishing Rabinowitz Floer homology of an exact filling.
For its construction and relation to symplectic homology see
\cite{CF,CFO}. Shelukhin \cite[Theorem~B]{Shelukhin} gives a
smallness criterion, and Cant and Hedicke \cite[Theorem~1]{CantH}
give examples on spheres with no translated points. Under
orderability of the universal cover of the Legendrian isotopy
class of the diagonal, Allais and Arlove \cite[Corollary~1.5]{AA}
obtain two distinct pairs $(y,t)$ for a contactomorphism isotopic
to the identity. Their points may differ. In \eqref{eq:readings}
both readings refer to the same output pair by construction.
We impose a condition on the endpoint of the Hamiltonian motion.
The motion need not lift a contactomorphism.

\subsection{From a chord-free interval to an area bound}
Mohnke \cite{Mohnke} sweeps a Legendrian by the Reeb flow and
varies the symplectization coordinate along a closed plane curve.
An interval without chords makes the sweep embedded. Its length
then enters a lower bound for disk area. Related approaches to
the chord problem use handle attachment \cite{Cieliebak} or the
cobordism maps of embedded contact homology in dimension three
\cite{HT1,HT2}. For chords between a Legendrian and its image,
compare the energy estimate of Dimitroglou Rizell and Sullivan
\cite{DRS} and the displacement criterion for strict
contactomorphisms in \cite[Lemma~8]{Cant}.

Zhou \cite[Theorem~1.3 and Corollary~1.6]{Zhou} obtains a uniform
minimal-area bound under symplectic asphericity and vanishing
symplectic cohomology, with a chord theorem on exactly filled
boundaries. Bro\'ci\'c and Cant \cite[Theorem~6]{BCant} thicken a
sufficiently fast embedded Legendrian sweep on a Liouville boundary
to an exact embedding of a cotangent neighbourhood times a disk.
The disk area records the time scale for Viterbo restriction
\cite{ViterboTransfer}. For the foundations of symplectic homology
see \cite{CFH,CO,FH}. The distinction between
exact and strong cobordisms also appears in symplectic field theory
\cite{EGH}, for example in the functors of Moreno and Zhou
\cite{MZ,MZstrong}. In our setting $\Sigma$ is noncompact and the
two filling forms need be exact only on their ends. The proof of
Lemma~\ref{lem:disk} uses this exactness to bound the areas of disks
and a separate argument to exclude sphere bubbles.

\subsection{Four sets and two different intersection questions}
The product $wh$ has a planar interpretation. On a symplectic
surface let $a_1,\ldots,a_4$ be the cyclically ordered sides of a
quadrilateral of area $A$. The invariant $pb_4(a_1,a_3,a_2,a_4)$
is the infimum of $\|\{F,G\}\|_\infty$ over smooth compactly
supported functions $F,G$ separating the two pairs of opposite
sides at levels $0$ and $1$. On a surface
of total area $B$, Buhovsky, Entov and Polterovich
\cite[Theorem~1.20]{BEP} compute it as
$\max\{1/A,1/(B-A)\}$. Thus the reciprocal for our rectangle in
the plane is $wh$. The pulled-back two-form $j^*\Omega$ has a five-dimensional kernel.
The planar formula alone gives no displacement bound in the product.

In the terminology of Entov and Polterovich \cite[\S1.2]{EP}, our
four faces form the \emph{Lagrangian tetragon} of the time-$c$ Reeb
translate of $\Delta$ when $h<S_\alpha$. The constant-radius faces
are the Reeb sweeps, and the constant-time faces are the radial
cylinders over their ends. For Hamiltonians separating one pair
of opposite faces, \cite[Theorem~1.12]{EP} gives interlinking of
the other pair with constant $(b-a)h$. The autonomous and
time-dependent conclusions require, respectively, nonexactness
and stable nonexactness of the pair. For contact interlinking
between the zero section in a jet space and the jet of a positive
function see \cite[Theorem~1.5(i)]{EPL}. Ganor
\cite[Theorem~A(1)]{Ganor} obtains the constant
$(b-a)\dist(x,y)$ for autonomous interlinking of two cospheres of
radii $a,b$ and two cotangent fibres over distinct points $x,y$
of a closed Riemannian manifold.

Our question asks whether the \emph{union} of the four faces meets
its time-one image. The generator is measured on the moving union.
It need not separate any prescribed pair. A return may involve
different faces and different values of both parameters. This
freedom is precisely why extracting a positive time from a return
requires the extra hypothesis in Theorem~\ref{th:shift}.

\subsection{Shortening a Reeb path}
A close comparison is Shelukhin's chord theorem
\cite[Theorem~14 and Remark~15(iii)]{ShelukhinChord}. Here weak non-orderability means the existence of a positive
loop of contactomorphisms. For displacement type, a closed Lagrangian in the
symplectization on which the Liouville form has period group
$\rho\Z$, with $\rho>0$, must have displacement energy at least
$\rho$. An exact one must be nondisplaceable
\cite[Definitions~7 and 13]{ShelukhinChord}. For a closed contact
manifold satisfying both conditions, consider those $S>0$ for which a nonnegative contact Hamiltonian of contact
Hofer length less than $S$ generates the time-$S$ Reeb map at its
endpoint. Twice the infimum of these $S$ bounds the shortest chord.
In the present problem the diagonal lives in the
noncompact contact product, and motions can enter the two compact
filling regions. Moreover, the endpoint condition is imposed only
at the common output radii of Definition~\ref{def:eligible}.

One can also measure contact paths by the barcodes of ideal boundary
maps \cite{CantBarcode}, by spectral invariants from non-eternal
classes \cite{Eternal}, or by contact Hamiltonian Floer theory
\cite{DUZ}. The quantity needed here is the oscillation of a
symplectic Hamiltonian on a prescribed moving subset. The next
section gives its relation to ordinary displacement energy.

\section{Four faces in a product of fillings}\label{sec:geometry}
\subsection{The common end coordinates}
A strong filling of $(Y,\xi)$ is a compact symplectic manifold
$(W,\omega)$ with contact boundary identified with $(Y,\xi)$, such
that near the boundary there is an outward pointing Liouville field
$Z$ with $\mathcal L_Z\omega=\omega$ and
$\beta_W=(\iota_Z\omega)|_Y$ a positive contact form for $\xi$.
The flow of $Z$ gives the end primitive $\rho\beta_W$ on the
completion $X$. Since $\alpha=f\beta_W$ for a positive function
$f$ on $Y$, setting $\rho=rf(y)$ gives the primitive $r\alpha$.
Compactness of $Y$ ensures that these coordinates contain
$(a_*,\infty)\times Y$ for some $a_*>0$.

Choose two such completions $X_0$ and $X_1$, possibly of the same
filling, and increase $a_*$ so that the coordinates exist on both.
Set
\[
 P=X_0^-\times X_1,\qquad
 \Omega=-\omega_0\oplus\omega_1,\qquad
 \lambda=-r_0\alpha_0+r_1\alpha_1 .
\]
The equality $\Omega=\dd\lambda$ is required only in the product of
the ends. Fix $a_*<a<b$, $c\in\R$ and $h>0$, and put
\[
 Q_h=[a,b]\times[c,c+h],\quad w=b-a,\qquad
 K_h=j(\partial Q_h\times Y),\quad
 j(r,s,y)=\big((r,y),(r,\phi^s y)\big).
\]
We suppress the dependence on the band and the time origin.
By a face we mean the restriction of $j$ to an edge times $Y$,
retaining the labels even when distinct points have the same image.

\begin{lemma}\label{lem:embed}
The pullbacks to the parameter space satisfy
\begin{equation}\label{eq:cancel}
                   j^*\lambda=r\,\dd s,\qquad
                   j^*\Omega=\dd r\wedge\dd s .
\end{equation}
The restriction of $j$ to $\partial Q_h\times Y$ is an embedding,
smooth on each face, if and only if $h<S_\alpha$. In that case
$j$ embeds $Q_h\times Y$ as a coisotropic submanifold with
characteristic distribution $\dd j(TY)$. Each face of $K_h$ is
Lagrangian.
\end{lemma}
\begin{proof}
Cartan's formula gives $\mathcal L_R\alpha=0$. The evaluation map
$(s,y)\mapsto\phi^s y$ pulls $\alpha$ back to $\alpha+\dd s$,
proving \eqref{eq:cancel}. The first factor of $j$ recovers $r,y$,
and the derivative in $s$ of the second factor never vanishes.
The map is therefore an immersion. Distinct times in the window
with equal image give a period at most $h$. If $h\ge S_\alpha$,
a shortest orbit gives such a coincidence on the single edge $r=a$
at times $c$ and $c+S_\alpha$. For $h<S_\alpha$, compactness gives
the embedding. The kernel in \eqref{eq:cancel} has dimension five,
equal to the codimension of the image. On each six-dimensional
face the two-form vanishes. At a corner the adjacent tangent
spaces intersect precisely in $\dd j(TY)$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \draw[->] (.35,.18)--(6.2,.18) node[right] {$r$};
 \draw[->] (.65,-.04)--(.65,3.55) node[left] {$s$};
 \draw[line width=1.2pt] (1.22,.7)--(5.72,.7) (1.22,2.99)--(5.72,2.99);
 \draw[double,double distance=1.5pt] (1.22,.7)--(1.22,2.99) (5.72,.7)--(5.72,2.99);
 \foreach \x in {1.22,5.72}{\foreach \y in {.7,2.99}{\fill (\x,\y) circle (1.55pt);}}
 \node[left] at (.65,.7) {$c$}; \node[left] at (.65,2.99) {$c+h$};
 \node[below] at (1.22,.18) {$a$}; \node[below] at (5.72,.18) {$b$};
 \draw[rounded corners=10pt,dashed,thick] (1.46,.92) rectangle (5.48,2.77);
 \node at (3.47,1.85) {$D$};
 \draw[line width=1.2pt] (7.4,2.84)--(8.27,2.84);
 \node[anchor=west] at (8.5,2.84) {fixed separation};
 \draw[double,double distance=1.5pt] (7.4,2.13)--(8.27,2.13);
 \node[anchor=west] at (8.5,2.13) {fixed radius};
 \fill (7.835,1.42) circle (1.55pt);
 \node[anchor=west] at (8.5,1.42) {a copy of $Y$};
 \draw[thick,dashed] (7.4,.71)--(8.27,.71);
 \node[anchor=west] at (8.5,.71) {smooth curve $\partial D$};
\end{tikzpicture}
\caption{The rectangle and an inner smoothing. Each point of
$\partial Q_h$ parametrizes a copy of $Y$ in the union of the faces.}
\label{fig:rectangle}
\end{figure}

The characteristic leaves in the interior are the copies of $Y$
at fixed $(r,s)$. A leafwise intersection there would keep both
parameters fixed. Compare the intersection theory for smooth
coisotropics in \cite{Ginzburg,Gurel,Ziltener} and the result of
Albers and Frauenfelder \cite[Theorem~A]{AF} for a bounding
hypersurface of restricted contact type below the least
ambient-contractible Reeb period. Here the solid has boundary
and corners, and an intersection of the faces is sufficient.
Requiring the same leaf would impose $r'=r$ and $s'=s$ on the two
labels of a return.

\subsection{Hamiltonian motion}
We adopt $\iota_{X_H}\Omega=-\dd H$. A Hamiltonian motion of a
compact set $K\subset P$ is a pair $(F,H)$ consisting of symplectic
embeddings $F_t:U\to P$, $0\le t\le1$, of a neighbourhood of $K$
and a smooth Hamiltonian $H_t$ on the moving neighbourhood $F_tU$.
We require $F_0$ to be the inclusion and
$\partial_t F_t=X_{H_t}\circ F_t$. For a real function $g$ on a
compact set $B$ put $\osc_B g=\max_B g-\min_B g$. Define
\begin{equation}\label{eq:cost}
 E(F,H;K)=\int_0^1\osc_{F_tK}H_t\,\dd t,\qquad
 \Hofer{H}=\int_0^1\osc_P H_t\,\dd t
\end{equation}
where the second expression is used for global compactly supported
Hamiltonians. We abbreviate the first by $E(F,K)$ with the generator
understood. For connected $K$ this cost is independent of the choice
of generator, since two generators differ by a spatial constant on
$F_tK$. For disconnected $K$ the constants on different components
may differ. We write $e_P(K)$ for the infimum of $\Hofer{H}$
over global compactly supported Hamiltonians satisfying
$\phi_H^1(K)\cap K=\varnothing$.
A return means a point of $F_1K\cap K$. We impose no condition on
the intermediate images of $K$.

Hofer's length \cite{HoferEnergy} gives a distance on Hamiltonian
images of a compact Lagrangian \cite{ChekanovMetric}. For more
general subsets see \cite{UsherNorm}. Usher
\cite[Proposition~1.2]{UsherClosed} identifies the infimum of
lengths between two such images with the infimum of oscillations
integrated on the moving set. His Theorem~1.3 also gives a formula
using the fixed initial set. We need an extension for a specified
\emph{local} motion which preserves every labelled trajectory on $K$.

\begin{lemma}\label{lem:cutoff}
For every $\eta>0$ the restriction of a motion to $K$ is induced
by a compactly supported Hamiltonian of length at most $E(F,K)+\eta$.
\end{lemma}
\begin{proof}
Let $M(t)$ and $m(t)$ denote the extrema in the first integral
of \eqref{eq:cost}. They are continuous. Subtract a smooth time
function within $\eta/4$ of $(M+m)/2$. On a sufficiently small
neighbourhood of the compact trace $\{(t,F_t x):x\in K\}$ the
absolute value of the resulting function is at most
$(M(t)-m(t))/2+\eta/2$. Multiply by a cutoff in $[0,1]$ supported
there and equal to one near the trace. Extension by zero leaves
the vector field unchanged along the trajectories and gives the
stated length bound.
\end{proof}

\section{The displacement threshold}\label{sec:cost}
For a smooth closed disk $D\subset\operatorname{int}Q_h$ write
\[
          L_D=j(\partial D\times Y),\qquad
          |D|=\int_D\dd r\wedge\dd s .
\]
For $h<S_\alpha$ this is a compact embedded Lagrangian.
We prove the following estimate in Appendix~\ref{sec:analytic}.

\begin{lemma}[Smooth suspension estimate]\label{lem:disk}
Let $X_0$ and $X_1$ be completions of strong fillings as in
Section~\ref{sec:geometry}. If $h<S_\alpha$, then
$e_P(L_D)\ge |D|$ for every smooth closed disk
$D\subset\operatorname{int}Q_h$.
\end{lemma}

\begin{theorem}[Sharp displacement threshold]\label{th:threshold}
For every $h<S_\alpha$ one has
\begin{equation}\label{eq:threshold}
 e_P(K_h)=\inf\{E(F,K_h):F_1K_h\cap K_h=\varnothing\}=wh .
\end{equation}
No displacing motion attains this infimum. In particular,
\begin{equation}\label{eq:alternative}
 E(F,K_h)\le wh\quad\Longrightarrow\quad
 S_\alpha\le h\quad\text{or}\quad F_1K_h\cap K_h\ne\varnothing .
\end{equation}
\end{theorem}

\begin{proof}
Lemma~\ref{lem:cutoff} and restriction of global motions give the
first equality. Suppose that $F_1K_h$ is disjoint from $K_h$.
Take a compactly supported extension as in Lemma~\ref{lem:cutoff}.
Choose smooth disks $D_i$ in the interior with $|D_i|\to wh$ and
$\partial D_i\to\partial Q_h$ in Hausdorff distance. For instance,
one can first shrink the rectangle and then round its corners.
The associated Lagrangians converge to $K_h$ in Hausdorff distance.
The extension displaces $L_{D_i}$ for all sufficiently large $i$
by compact separation. Lemma~\ref{lem:disk} gives
\[
                    |D_i|\le E(F,K_h)+\eta .
\]
Letting $i\to\infty$ and then $\eta\downarrow0$ proves the lower
bound.

For a smooth closed coisotropic, constancy of the Hamiltonian on
the submanifold forces motion along the characteristic leaves.
See \cite[Theorem~3]{HLS} for a continuous Hamiltonian version.
We check directly what happens at the corners in the equality case.

Suppose a displacer has $E(F,K_h)=wh$. Let $t_*>0$ be the first
time at which the accumulated cost reaches $wh$. We claim that
$F_{t_*}K_h=F_1K_h$. This holds immediately for $t_*=1$. Otherwise
$H_t\circ F_t$ is constant on $K_h$ for each $t\in[t_*,1]$ by
continuity and vanishing of the remaining integral. Since every
face is Lagrangian, $X_{H_t\circ F_t}$ is tangent to each face,
including its boundary by continuity. It is tangent to their
intersections as well. The flow of its negative preserves the
compact union of faces and satisfies
\[
 \dot x_t=-X_{H_t\circ F_t}(x_t)
       \quad\Longrightarrow\quad \frac{\dd}{\dd t}F_t(x_t)=0.
\]
This proves the claim. The two compact sets are still disjoint at
some time strictly before $t_*$. Restricting the motion to that
time interval and reparametrizing contradicts the lower bound.

For the upper bound take $\rho>0$. Enlarge the radial interval to
$[a,b+w+\rho]$ and take a slightly larger open rectangle containing
this enlarged rectangle, with time height still below $S_\alpha$.
On its embedded product with $Y$ prescribe
\[
                 H=-(w+\rho)(s-c-h/2).
\]
Extend this function smoothly near the compact region swept out
by the radial translations under consideration. Its differential
annihilates the characteristic distribution, so its Hamiltonian
field is tangent to the coisotropic submanifold. By
\eqref{eq:cancel} the projected velocity is $(w+\rho,0)$.
Every point ends at a radius greater than $b$, and the oscillation
on the moving faces is $(w+\rho)h$ at all times. Let $\rho$ tend
to zero. This proves \eqref{eq:threshold} and the assertion about
attainment, whence \eqref{eq:alternative}.
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}[Uniform formulation]\label{cor:sup}
Fix the form, the fillings, the band and $c$. Let $\mathcal H$
consist of the $h>0$ for which $j|_{\partial Q_h\times Y}$ is
an embedding. Then
\begin{equation}\label{eq:sup}
                  \sup_{h\in\mathcal H} e_P(K_h)=w S_\alpha .
\end{equation}
Consequently the existence of a closed orbit is equivalent to the
following assertion. There is a finite $C$ such that for each
$h\in\mathcal H$ some motion displaces $K_h$ at cost at most $C$.
The motion may depend on $h$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:embed}, $\mathcal H=(0,S_\alpha)$. Take the
supremum in \eqref{eq:threshold}. If $S_\alpha$ is finite, one can
take $C=wS_\alpha$ even for actual motions. For each $h<S_\alpha$
choose $0<\rho<w(S_\alpha-h)/h$ in the radial translation above.
Its cost $(w+\rho)h$ is less than $C$. Conversely, any such bound
implies $S_\alpha\le C/w$.
\end{proof}

The restriction to $\mathcal H$ is essential, as
Proposition~\ref{prop:torus} will show. For a single rectangle
\eqref{eq:alternative} requires an actual motion at or below
the area. Equality of the infimum with the area does not provide
one.

There are two useful comparisons for \eqref{eq:sup}. The classical
energy--capacity inequalities \cite{HZ,LM,UsherSharp} bound capacities
by displacement energy. For example, on a closed symplectic manifold
Usher bounds the $\pi_1$-sensitive Hofer--Zehnder capacity in this
way. Our lower bound comes from Lagrangians approaching a set with
empty interior. The Lagrangian capacity of Cieliebak and Mohnke
\cite{CM} takes a supremum of minimal disk areas over embedded
Lagrangian tori. For related bounds using regular coisotropics and
spectral capacities of neighbourhoods see \cite{CZ,SwZ}.
In \eqref{eq:sup} the family is specified by $\alpha$ and the
quantity being optimized is the displacement energy of the faces.
The embedding condition itself detects the first period.

\section{Positive time at a forced intersection}\label{sec:positive}
Fix $d>0$ and a Riemannian metric $g$ on $Y$ satisfying
$g(R,\cdot)=\alpha$. Such a metric is obtained by declaring $R$
to be a unit vector orthogonal to $\xi$ and choosing any metric on
$\xi$. Throughout this section $0<h<d$.

\begin{definition}\label{def:eligible}
A triple $(r,s,y)\in\partial Q_h\times Y$ is \emph{eligible} for a
motion $F$ if its image at time one has the form
\[
           F_1j(r,s,y)=((r',u),(r',v)),\qquad a\le r'\le b .
\]
For each eligible triple set $z=\phi^{s+d}u$ and define
\[
 \varepsilon=\sup_{\text{eligible triples}}\dist_g(v,z),\qquad
 \ell(v,z)=\alpha_v(\exp_v^{-1}z)
       \quad\text{if }\dist_g(v,z)<\inj(Y,g).
\]
Set $\varepsilon=0$ when the eligible set is empty. We call $\ell$
the signed lag. Neither $r'=r$ nor $u=y$ is required.
\end{definition}

Every return gives an eligible triple. Testing eligibility requires
only the common output radius and its position in the band.
In particular one need not determine the parameter $s'$ of a return
before verifying the hypotheses below.

\begin{theorem}[Four-edge reduction]\label{th:shift}
Suppose a sequence of rectangles and motions with the same
$\alpha,g,d$ satisfies
\[
       0<h_j<d,\qquad E(F^j,K_{h_j})\le w_jh_j,\qquad
                              \varepsilon_j\longrightarrow0 .
\]
The fillings, radial intervals and time origins may vary. Write
$\delta_j=d-h_j$. Assume that for all sufficiently large $j$,
every eligible triple satisfies
\begin{equation}\label{eq:strip}
   0\le s-c_j\le\varepsilon_j-\delta_j
   \quad\Longrightarrow\quad
   \ell(v,z)<\delta_j+s-c_j .
\end{equation}
Then
\begin{equation}\label{eq:bound}
                    S_\alpha\le d+\liminf_{j\to\infty}h_j .
\end{equation}
For a single motion of cost at most $wh$, the exact condition
$v=\phi^{s+d}u$ on all eligible triples implies $S_\alpha\le d+h$.
\end{theorem}

\begin{proof}
A period of length at most any $h_j$ suffices, since $h_j<d$.
Otherwise Theorem~\ref{th:threshold} gives a return at every stage.
Suppress the index and write the return as
\[
 F_1j(r,s,y)=j(r',s',u),\qquad v=\phi^{s'}u .
\]
Define $x=s-c$, $q=c+h-s'$ and $\delta=d-h$. Then
\begin{equation}\label{eq:time}
  z=\phi^T v,\qquad T=d+s-s'=\delta+x+q,\qquad
                  0<\delta\le T\le d+h .
\end{equation}
In the exact case $z=v$ and the statement follows.

For the approximate case choose a fixed number
$0<\tau<\min\{\inj(Y,g),d\}$. The integral curves of $R$ are
unit-speed geodesics, a special case of the geodesibility criterion
in \cite[Proposition~3.3]{GeigesVolume}. Indeed, for the Levi-Civita connection and
any vector field $V$,
\[
 \dd\alpha(R,V)=g(\nabla_R R,V)-g(\nabla_V R,R)=g(\nabla_R R,V).
\]
The left side vanishes. Thus $\exp_v^{-1}(\phi^t v)=tR_v$ for
$0\le t\le\tau$. A return with $T\le\tau$ would satisfy
\begin{equation}\label{eq:short}
             \delta+x\le T=\ell(v,z)=\dist_g(v,z)\le\varepsilon .
\end{equation}
It would lie in the strip in \eqref{eq:strip} and violate its strict
inequality. Hence every return at a sufficiently late stage satisfies
$T>\tau$, even if $\delta_j\to0$.

Choose a subsequence realizing the lower limit in \eqref{eq:bound}
and one return at each of its stages. Pass to a further subsequence
such that $(v_j,T_j)$ converges in $Y\times[\tau,2d]$. Since
$\dist_g(v_j,\phi^{T_j}v_j)\le\varepsilon_j$, the limit satisfies
$\phi^T v=v$. The upper bound follows from \eqref{eq:time}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \fill[black!10] (.68,.55) rectangle (5.8,1.14);
 \fill[black!10] (.68,2.77) rectangle (5.8,3.36);
 \draw[thick] (.68,.55) rectangle (5.8,3.36);
 \draw[dashed] (.68,1.14)--(5.8,1.14) (.68,2.77)--(5.8,2.77);
 \node at (3.24,.84) {initial strip};
 \node at (3.24,3.06) {final strip};
 \draw[->,thick] (.68,.94) to[out=54,in=210] (5.8,2.91);
 \fill (.68,.94) circle (1.55pt); \fill (5.8,2.91) circle (1.55pt);
 \node[left] at (.68,.55) {$c$}; \node[left] at (.68,3.36) {$c+h$};
 \fill[black!10] (7.95,.55)--(10.47,.55)--(7.95,3.07)--cycle;
 \draw[->] (7.71,.55)--(13.13,.55) node[right] {$x$};
 \draw[->] (7.95,.31)--(7.95,3.50) node[left] {$q$};
 \draw[thick] (7.95,3.07)--(10.47,.55);
 \node[anchor=west] at (9.30,2.48) {$x+q\le\varepsilon-\delta$};
 \node[below] at (10.47,.55) {$\varepsilon-\delta$};
 \fill (7.95,.55) circle (1.65pt);
 \node[below left] at (7.95,.55) {$0$};
\end{tikzpicture}
\caption{The only possible short returns when $\varepsilon>\delta$.
The coordinates $x$ and $q$ measure the distances in time from the two
opposite faces. The bound $\ell\le\delta$ leaves only the origin.}
\label{fig:short}
\end{figure}

\begin{corollary}\label{cor:weak}
If $\varepsilon_j<\delta_j$ eventually, no signed bound is needed.
Alternatively, one may replace the strict bound in \eqref{eq:strip}
by $\ell\le\delta_j$ on the same strip, provided that, for every sufficiently large $j$, the image of the
initial time face under $F^j_1$ is disjoint from the final time face.
\end{corollary}
\begin{proof}
In the first case the strip is empty. In the second,
\eqref{eq:short} gives $\delta+x+q=\ell\le\delta$, hence
$x=q=0$. Such a return was excluded.
\end{proof}

\begin{corollary}[An exact shift on a solid]\label{cor:whole}
Let a motion be defined on a neighbourhood of
$j([a,b]\times[c,c+d]\times Y)$. Require the exact endpoint
condition of Theorem~\ref{th:shift} for every input in this solid
whose output has equal radii in $[a,b]$. Let $E$ be the cost on
the entire solid. Then
\[
                   E<wd\quad\Longrightarrow\quad S_\alpha\le d+E/w .
\]
\end{corollary}
\begin{proof}
If $E>0$, restrict to the faces of the subrectangle of height
$h=E/w$. Their cost is at most $E=wh$. If $E=0$, apply the same
argument to every $0<h<d$ and let $h$ decrease to zero.
\end{proof}

\subsection*{An exact test for short returns}
Fix $\varepsilon<\tau<\min\{\inj(Y,g),d\}$. An eligible input with
$t=\dist_g(v,z)$ and $x=s-c$ admits an outgoing label with $T\le\tau$
if and only if
\begin{equation}\label{eq:short-test}
 \ell(v,z)=t\ge\delta+x,\qquad
 \text{and either}\quad t=\delta+x\quad\text{or}\quad r'\in\{a,b\}.
\end{equation}
Indeed, \eqref{eq:short} gives $T=t$, so $s'=s+d-t>c$. The
outgoing label must therefore be final or radial. Conversely,
equality in $g(R_v,\exp_v^{-1}z)\le t$ gives
$\exp_v^{-1}z=tR_v$, hence $z=\phi^t v$. Thus $s'=s+d-t$
satisfies $v=\phi^{s'}u$ and $c<s'\le c+h$, with $(r',s')$
on the boundary by \eqref{eq:short-test}. Excluding just these
incidences for all large $j$ suffices in Theorem~\ref{th:shift}.

\section{The open step in the reduction}\label{sec:selection}
The next examples explain two obstacles to constructing the motions
in Problem~\ref{prob:selection}. Return times may tend to zero,
and a motion realizing the desired shift may use a period already
known. We cut off the Hamiltonians outside a neighbourhood of the
compact trajectories.

\begin{example}[Collapse to zero time]\label{ex:zero}
Choose $d$ so small that $2d<S_\alpha$ and let $h_j\uparrow d$.
The Hamiltonian $H_j=h_j r_1$ translates the second point by the
Reeb time $h_j$. Its cost is $w h_j$. Every point of the initial
time face reaches the final time face. For all sufficiently large $j$,
$\ell=\varepsilon_j=d-h_j$, by the geodesic calculation in
Theorem~\ref{th:shift}. Thus a weak inequality with no further
exclusion would give the false conclusion $S_\alpha\le2d$.
\end{example}

\begin{example}[Sharpness and the fixed shift]\label{ex:hopf}
For a regular Reeb flow as in the circle bundle construction of
Boothby and Wang \cite{BW}, the time parameter is defined along
each fibre modulo a common period. For the Hopf form
$\alpha=\frac12\sum_{k=1}^3(x_k\,\dd y_k-y_k\,\dd x_k)$ on
$S^5\subset\C^3$ the flow is $z\mapsto e^{2\mathrm i s}z$ and the
common least period is $P_0=\pi$. Use the completed ball in each
factor and the metric $g=\tfrac14g_{\mathrm{round}}$ on $S^5$.
Then $g(R,\cdot)=\alpha$ and $\inj(S^5,g)=P_0/2$.
The Hamiltonian $-hr_1$ has cost $wh$ and makes every input
eligible, with
\[
            v=\phi^{s-h}u,\qquad z=\phi^{d+h}v .
\]
For $P_0/2<d<P_0$ take $h=P_0-d$. This realizes the exact shift
and sends the final time face to the initial one, giving
$T=d+h=P_0$.

For a single approximate shift choose $0<\eta<P_0/6$ and put
$d=P_0/2-\eta$ and $h=d-\eta$. Then $z=\phi^{-3\eta}v$, so
\[
  \varepsilon=3\eta,\qquad \delta=\eta,\qquad
  \ell(v,z)=-3\eta<\delta+s-c .
\]
The strict inequality holds on the entire initial strip, yet
$2d<P_0$. As $\eta\downarrow0$, the error tends to zero while
$d$ varies with $\eta$.

Finally fix $d=P_0/2$ and let $h_j=d-\eta_j$ with
$0<\eta_j<d$ and $\eta_j\downarrow0$. Now
$\varepsilon_j=\delta_j=\eta_j$ and $\ell_j=-\eta_j$.
Theorem~\ref{th:shift} gives equality
$S_\alpha=d+\liminf_j h_j=2d$. These choices use the known period.
\end{example}

\begin{problem}[Construction of the motions]\label{prob:selection}
For each prescribed $(Y,\xi,\alpha)$ as in Section~\ref{sec:motivation},
construct from the boundary and its strong fillings at least one of
the following, without assuming that $\alpha$ has a periodic orbit.
\begin{enumerate}
\item Choose a rectangle and a Hamiltonian motion $F$ such that
$E(F,K_h)\le wh$ and $F_1K_h\cap K_h=\varnothing$.
We impose no embedding condition on $j$.
\item Choose $d>0$ and an adapted metric $g$. With $d$ and $g$
fixed, construct rectangles and motions $F^j$ with
\[
  0<h_j<d,\qquad E(F^j,K_{h_j})\le w_jh_j,\qquad
  \varepsilon_j\longrightarrow0 .
\]
Require \eqref{eq:strip} on all eligible inputs for all sufficiently
large $j$, allowing the variants of Corollary~\ref{cor:weak}.
\end{enumerate}
The alternative and its data may depend on $\alpha$. In \textup{(ii)}
the cost and all endpoint estimates at stage $j$ must hold for
the same motion $F^j$.
\end{problem}

\begin{theorem}[Reduction to geometric selection]\label{th:reduction}
Let $\mathcal F$ be a class of prescribed contact forms on strongly
fillable five-manifolds. If Problem~\ref{prob:selection} admits a
solution for every $\alpha\in\mathcal F$, then every such $\alpha$
has a periodic Reeb orbit.
\end{theorem}
\begin{proof}
In case \textup{(i)}, the intersection alternative in
\eqref{eq:alternative} is excluded, so $S_\alpha\le h$.
In case \textup{(ii)}, Theorem~\ref{th:shift} and
Corollary~\ref{cor:weak} give $S_\alpha\le 2d$.
\end{proof}

The existence of these motions for a general prescribed form remains
open. Proposition~\ref{prop:torus} rules out \textup{(i)} for some
forms, so displacement alone cannot solve Problem~\ref{prob:selection}
in general. To prove the conjecture it would suffice to solve the
problem for forms left undecided by other existence theorems.

Corollary~\ref{cor:sup} gives a separate equivalence. There the
missing estimate is a finite cost bound uniform over \emph{all}
embedded heights for a fixed form and band. Taking $C=wS_\alpha$
in its proof already assumes $S_\alpha<\infty$.

\section{A finite-cover obstruction to displacement}\label{sec:limits}
We show that the first alternative in Problem~\ref{prob:selection}
can fail at all heights, even for a flow with periodic orbits.

\begin{lemma}\label{lem:cover}
Suppose both fillings admit finite connected covers inducing the
same connected covering $\pi:\widetilde Y\to Y$ on their boundaries.
If $h<S_{\pi^*\alpha}$, then every displacer of $K_h$ downstairs
has cost strictly greater than $wh$.
\end{lemma}
\begin{proof}
Pull back the original form and the end coordinates. Since the Reeb
flows intertwine, the four faces upstairs project onto $K_h$, including
when $j$ has overlapping sheets downstairs. On the preimage of the
domain of a local motion, lift its paths starting at inclusion.
Uniqueness of reversed path lifting and injectivity downstairs give
embeddings upstairs. The generator is the pullback of $H_t$, with
the same oscillation on the moving faces. Displacement downstairs
implies displacement upstairs, where Theorem~\ref{th:threshold}
applies.
\end{proof}

\begin{proposition}\label{prop:torus}
Let $Y=S^*\T^3$ be the unit cosphere bundle of the flat torus
$\T^3=\R^3/\Z^3$, with $\alpha=p\cdot\dd q$. Then $S_\alpha=1$.
For every pair of strong fillings of $Y$,
every common end band and every $h>0$, a displacing motion of $K_h$
has cost strictly greater than $wh$.
\end{proposition}
\begin{proof}
The flow is $(q,p)\mapsto(q+sp,p)$ with $|p|=1$. The least period
on the cosphere of $\R^3/N\Z^3$ is $N$ for each positive integer
$N$. For the standard cotangent fillings these covers extend over
the fillings directly.

For any connected strong filling $W$, we claim that the inclusion
$\pi_1(Y)\to\pi_1(W)$ is an isomorphism. Use the circle translating
$q_3$. The induced splitting of $V=\T^2\times S^2$ has pieces
$V_\pm=\{\pm p_3\ge0\}\cong\T^2\times D^2$ with connected dividing
set $\{p_3=0\}$. The map on rational first homology from the dividing
set to either piece is onto. By Bowden, Gironella and Moreno
\cite[Theorem~B]{BGM}, the two base directions in $V_\pm$ therefore
inject into $H_1(W;\Q)$. The same theorem gives surjectivity of
$\pi_1(Y)\to\pi_1(W)$ since every symplectic six-manifold is semipositive.

Any primitive vector of $\Z^3$ can be made the first base direction.
For $A\in\mathrm{GL}(3,\Z)$ the map
\[
             (q,p)\longmapsto
             \left(Aq,\frac{A^{-T}p}{|A^{-T}p|}\right)
\]
pulls $\alpha$ back to $\alpha/|A^{-T}p|$. Apply the injection after
changing the boundary identification by this contactomorphism.
Compare the primitive-class argument in \cite[\S6.3]{BGM}.
It follows that every
nonzero element of $\pi_1(Y)=\Z^3$ has nonzero image in $H_1(W;\Q)$,
since it is a nonzero multiple of a primitive vector. This proves
the claim.

Choose an integer $N>h$ and take the connected covers corresponding
to $N\Z^3$ in the two fillings. The boundary covers are connected
by surjectivity and agree, with the original markings, with the
cosphere cover above. The contactomorphisms used to prove injectivity
are no longer involved. Apply Lemma~\ref{lem:cover}.
\end{proof}

In this example $e_P(K_h)\ge wh$ even beyond the first collision.
Taking the supremum over all heights in \eqref{eq:sup} would give
infinity for a form of least period one. The standard cotangent
fillings already suffice for this conclusion.

\subsection*{Lifting an approximate shift}
The covering argument also gives a necessary condition on any
sequence realizing alternative~\textup{(ii)} of
Problem~\ref{prob:selection} on this cosphere bundle. Fix an integer
$N>2d$ and lift each motion as in Lemma~\ref{lem:cover}, using the
same boundary cover at every stage and the pullback metric.
Let $\widetilde\varepsilon_j$ be the uniform error of the lifted
motion. Then for all sufficiently large $j$,
\[
                 \widetilde\varepsilon_j\ge\inj(Y,g).
\]
Indeed, if the strict reverse inequality holds along a subsequence,
every minimizing segment between a lifted pair of endpoints projects
to a minimizing segment downstairs. Projection therefore preserves
the endpoint distances and signed lags on this subsequence. Eligibility
depends only on the output radii, so every eligible input downstairs
has an eligible lift. Thus $\widetilde\varepsilon_j=\varepsilon_j$
on the subsequence and the same strip estimate holds upstairs.
The face exclusion in Corollary~\ref{cor:weak} also lifts when it is
required. Costs are unchanged. Theorem~\ref{th:shift} on the cover
now gives $N\le 2d$, a contradiction. This leaves open the possibility
of a shift whose errors tend to zero only downstairs.

\subsection*{Comparison with existence results}

The role of the covering argument can be seen by comparing three
questions on the same cosphere bundle. First, the periodic orbit
problem itself admits a much stronger conclusion here. Every
positive multiple $f\alpha$ is the pullback of the cotangent
primitive to the radial graph $(q,p)\mapsto(q,f(q,p)p)$.
This graph bounds a compact domain containing the zero section,
and the radial Liouville field is outward transverse. Weber
\cite[Theorem~C]{Weber} therefore gives a closed characteristic in
every nontrivial projected free homotopy class. For the relation to
the shortest length in a class and the underlying cotangent Floer
theory see \cite[Theorem~4.3]{Weber}, \cite[Theorem~B]{BPS} and
\cite{AS,AScorr}. The orientation correction in \cite{AScorr}
involves the second Stiefel--Whitney class, which vanishes for
the torus.

Second, Guo and Zhou \cite[Theorem~1.2]{GuoZhou} prove the chord
conjecture for closed Legendrians in $S^*\T^3$ for every supporting
form. See also \cite{BCant}. The Legendrian $\Delta$ used here lies
in the contact product of this cosphere bundle. Third, for extending
covers across fillings, Geiges, Kwon and Zehmisch
\cite[Theorem~1.1]{GKZ} obtain diffeomorphism uniqueness under
symplectic asphericity. Proposition~\ref{prop:torus} needs only
the map of fundamental groups, but needs it for every strong filling
and with the given boundary identification.

\appendix
\section{The smooth suspension estimate}\label{sec:analytic}
We prove Lemma~\ref{lem:disk}. First we translate the suspension
outward to obtain a lower bound for the areas of holomorphic disks.
We then use a family of perturbed disks with a fixed boundary value
to pass from this area bound to the displacement estimate. The
split almost complex structure permits us to exclude sphere bubbles
in the two six-dimensional factors.

Fix $h<S_\alpha$, a smooth disk $D\subset\operatorname{int}Q_h$,
$A=|D|$ and $L=L_D$. If both symplectic forms have global primitives
agreeing with $r_i\alpha_i$ at infinity, one can work directly with
Chekanov's energy inequality \cite{Chekanov}. In the formulation of
\cite[\S3, Theorem~8]{Ziltener}, one considers the minimum of the
sphere and disk area thresholds for each admissible almost
complex structure and then takes the supremum. See also
\cite{Tonnelier}. Translate the suspension outward as below until
the global primitives agree with the end primitives on its band.
Stokes' theorem and \eqref{eq:cancel} then give disk areas in
$A\Z$, while every sphere has area zero. The completions admit
geometrically bounded compatible structures, with conical metrics
outside compact sets, and so does their signed product. The lower
bound follows in the exact case. For nonexact fillings the Stokes
calculation applies only in the ends, and positive sphere areas
may be smaller than $A$.

\subsection{Translation and confinement}\label{sec:translation}
For $\rho\ge0$ use the embedding
\[
 j_\rho(r,s,y)=\big((r+\rho,y),(r+\rho,\phi^s y)\big),
 \qquad L_\rho=j_\rho(\partial D\times Y).
\]
Its variation satisfies
\[
          j_\rho^*(\iota_{\partial_\rho j_\rho}\Omega)=\dd s .
\]
In this formula contraction is taken along the embedding. The
restriction of a generating Hamiltonian to $L_\rho$ may therefore
be chosen to be $-s$. Indeed its field and the translation velocity
differ by a tangent vector since $L_\rho$ is Lagrangian. This is the exact
isotopy criterion of \cite[Lemmas~2.1--2.2]{AkveldSalamon}, with
our convention $\iota_{X_H}\Omega=-\dd H$. The function
$s$ is single-valued on $L_\rho$ by Lemma~\ref{lem:embed}.
Extending along the compact trace of any finite translation interval
gives a compactly supported Hamiltonian isotopy of the images.
Conjugation of displacers yields
\begin{equation}\label{eq:invariance}
                       e_P(L_\rho)=e_P(L).
\end{equation}

Choose compatible structures $J_i$ on $X_i$ which on the outer ends
satisfy $J_i\partial_{\log r_i}=R$ and preserve $\xi$, with a fixed
$\dd\alpha$-compatible restriction to $\xi$ independent of $r_i$.
Set $J=(-J_0)\oplus J_1$. With the corresponding metric, the end
in the variable $2\sqrt{r_i}$ is a Riemannian cone outside a compact
set. The projected areas of a $J$-holomorphic curve are nonnegative
and add to its total area, using conjugation of the domain on the
first projection.

\begin{lemma}\label{lem:shell}
For all sufficiently large $\rho$, every nonconstant
$J$-holomorphic disk with boundary on $L_\rho$ has area at least $A$.
\end{lemma}
\begin{proof}
A projected disk with boundary above $2M$ that reaches below $M$
has area at least $\kappa M$, where $\kappa>0$ is independent of
large $M$. Indeed, rescale the shell $M\le r_i\le 2M$ to
$1\le r_i\le2$. The cylindrical structure is unchanged and the
original symplectic form is $M$ times the rescaled form.

Here are the details needed to apply the compact-target monotonicity
lemma \cite[Lemma~5.2]{BEHWZ}. Cover the rescaled middle level
$r_i=3/2$ by finitely many Darboux balls $B_R$ with concentric
balls $B_{4R}$ contained in the open shell. In each chart embed
$B_{4R}$ symplectically in a sufficiently large flat symplectic
torus. Extend the compatible structure from $B_{3R}$ to the torus
by interpolating its metric with the flat metric outside $B_{3R}$
and applying polar decomposition with the symplectic form.
For a point of the projected disk on the middle level, choose a
chart with that point in $B_R$. Cut the disk at a regular value
of the chart radius between $2R$ and $3R$ and keep the component
containing the chosen preimage. Its boundary lies outside $B_{2R}$.
Use a metric ball about the image point of radius smaller than
both the torus injectivity radius and the distance from
$\overline B_R$ to the complement of $B_{2R}$. Monotonicity gives
a positive area bound in this chart. Taking the minimum over the
finite cover gives $\kappa>0$ independently of $M$. Rescaling
restores the factor $M$. For the first projection apply this
argument after conjugating the domain.

Choose $\kappa M>A$ and then $\rho$ so large that both boundary
projections are above $2M$. A disk of area less than $A$ lies in
the product of the exact ends. Its boundary lifts to
$\partial D\times Y$ and has a well-defined winding number $k$
around $\partial D$. Hence its area is
\[
        k\int_{\partial D}(r+\rho)\,\dd s
                =k\int_D\dd r\wedge\dd s=kA,\qquad k\in\Z .
\]
The term involving $\rho$ vanishes because $s$ is real-valued.
Positive area less than $A$ is impossible.
\end{proof}

\subsection{The sphere images in each factor}\label{sec:spheres}
On the cylindrical end of either factor, $\log r_i$ is subharmonic
along a $J_i$-holomorphic curve. In conformal coordinates $(s,t)$
with $v_t=J_iv_s$, one has
\[
     \Delta(\log r_i\circ v)=\dd\alpha(\pi_\xi v_s,J_i\pi_\xi v_s)
                       \ge0 ,
\]
where $\pi_\xi$ denotes projection along the radial and Reeb
directions. For maximum principles with more general Hamiltonian
terms on the end see \cite{MU}. A nonconstant sphere cannot intersect the open outer
end, by the maximum principle and unique continuation. Choose the
$J_i$ generically in the remaining region, keeping the outer
structures fixed. Every simple sphere has an injective point in
the region of variation. We use simple-curve transversality, the
index formula and factorization of closed curves as in
\cite{MS} and \cite[Theorems~2.29, 6.23 and 7.2]{Wendl}. For the
factorization through a simple sphere and the density of its
injective points see also \cite[Theorem~2.120 and Corollary~2.122]{WendlCurves}.

The unmarked index of a simple sphere in a real six-manifold is
$2\langle c_1,[v]\rangle$. There are consequently no simple spheres
of negative Chern number. The simple spheres of Chern number zero,
modulo reparametrization, form a discrete second countable space
in each class, and there are countably many classes. Their images
are therefore covered by countably many smooth maps from $S^2$.
A multiple cover introduces no new image and multiplies the Chern
number by its degree.

For a sphere in $P$, the Chern number of the first factor computed
with $-J_0$ equals the $J_0$-Chern number of its conjugated
projection. The two projected Chern numbers thus add and are
nonnegative. In particular every nonconstant sphere of Chern number
zero in $P$ has image contained in one of countably many smooth
images of dimension at most eight, of the form
\begin{equation}\label{eq:images}
                S^2\times X_1\longrightarrow P,\qquad
                X_0\times S^2\longrightarrow P .
\end{equation}
One uses a nonconstant projection and the identity on the other
factor. These images are disjoint from $L_\rho$ for $\rho$ as in
Lemma~\ref{lem:shell}, taken sufficiently large.

\subsection{The parametrized disk equation}\label{sec:family}
Suppose, to obtain a contradiction, that $e_P(L)<A$. By
\eqref{eq:invariance} choose a compactly supported Hamiltonian $H$
displacing $L'=L_\rho$, with $l=\Hofer{H}<A$, and choose $\epsilon>0$
such that $l+\epsilon<A$. We use a cutoff deformation of the type
considered by Oh \cite[\S3 and Proposition~5.3]{Oh}. The exclusion
of spheres below will use the dimension of each factor.

Parametrize the closed disk minus two boundary points by the strip
$(\sigma,t)\in\R\times[0,1]$. Maps are defined on the compactified
disk and the parametrization is fixed. At a third boundary point
$\zeta$ impose $u(\zeta)=p_*$ for a fixed $p_*\in L'$. Let
$\chi:\R\to[0,1]$ be compactly supported, rising monotonically from
zero to one, constant at one on an interval of length $B$, and
decreasing monotonically to zero. For $q\in[0,1]$ set
\begin{align}
 F_{q,\sigma,t}&=q\chi(\sigma)H_t+G_{q,\sigma,t},\label{eq:forcing}\\
 \partial_\sigma u+J(u)(\partial_tu-X_{F_{q,\sigma,t}}(u))&=0,
 \qquad u(\partial\D)\subset L'.\label{eq:disk}
\end{align}
Here the perturbation $G_{q,\sigma,t}$ is a family of functions
on the target, vanishes at $q=0,1$, has compact support away from
the strip ends, and satisfies
\begin{equation}\label{eq:allowance}
 \int_{\R\times[0,1]}\sup_{x\in P}
       |\partial_\sigma G_{q,\sigma,t}(x)|\,\dd\sigma\,\dd t
                                  <\epsilon
\end{equation}
uniformly in $q$. The equation extends over
both punctures as the ordinary disk equation.

Consider first the relative homology class $[u]=0$ in
$H_2(P,L';\Z)$. The energy identity for any class is
\begin{equation}\label{eq:identity}
 E_J(u):=\int|\partial_\sigma u|_J^2\,\dd\sigma\,\dd t
       =\int_{\D}u^*\Omega+
        \int (\partial_\sigma F_{q,\sigma,t})(u)\,\dd\sigma\,\dd t .
\end{equation}
Indeed, $\partial_t u-X_F=J\partial_\sigma u$ and
$\Omega(\partial_\sigma u,X_F)=\dd_x F(\partial_\sigma u)$.
The total derivative of $F_{q,\sigma,t}(u)$ integrates to zero
in $\sigma$ since the forcing vanishes near the strip ends.
The increasing and decreasing parts of $\chi$ contribute at most
$q\int_0^1\max H_t\,\dd t$ and $-q\int_0^1\min H_t\,\dd t$,
respectively, giving $ql$ in sum.
Compare \cite[Proposition~5.4 and (5.7)--(5.9)]{FOOO} for the
cutoff strip estimate. The additional term here is bounded by
\eqref{eq:allowance}.
Thus $E_J(u)\le ql+\epsilon$ in the zero class.

At $q=0$ the only solution is the constant disk $p_*$. The linearized
real-boundary Cauchy--Riemann operator there is surjective, and its
kernel of constant vectors evaluates isomorphically to $T_{p_*}L'$.
Consequently the constrained endpoint is regular. At $q=1$ the
perturbation vanishes and every slice of the plateau gives a path
$t\mapsto(\phi_H^t)^{-1}u(\sigma,t)$ joining $L'$ to
$(\phi_H^1)^{-1}L'$. Write $D_H$ for the distance between these
disjoint compact sets and put
$M_H=\sup_{t,x}\|D_x((\phi_H^t)^{-1})\|$.
Compact support gives $M_H<\infty$. The speed of the pulled-back
path is at most $M_H|\partial_tu-X_{H_t}(u)|_J$. Cauchy--Schwarz
therefore gives
\[
       \int_0^1|\partial_tu-X_{H_t}(u)|_J^2\,\dd t
       \ge (D_H/M_H)^2=:c_0>0 .
\]
Fix $B>(l+\epsilon)/c_0$. Equation~\eqref{eq:identity} excludes
a solution at $q=1$ in every class of nonpositive area.

\subsection{Regularity and the interior marked point}\label{sec:regularity}
Since the forcing vanishes near the strip ends, the index is that
of a real Cauchy--Riemann operator on the compact disk. See
\cite[Theorem~C.1.10]{MS} and the formulas in
\cite[\S2.1]{WendlBoundary} and \cite[Theorem~3 and Remark~4]{CantIndex}
with no punctures. For a fixed domain its real Fredholm index is
$\dim L'+\mu([u])$, where $\mu$ denotes the Maslov index. The
boundary point constraint subtracts $\dim L'$, and the parameter
adds one. Hence the expected dimension is
\begin{equation}\label{eq:index}
                           1+\mu([u]).
\end{equation}
There is no quotient by disk automorphisms. Both area and Maslov
index factor through relative homology. We require regularity in
the zero class and in every possible principal class after bubbling.
For Maslov index zero we also require transversality of evaluation
at one free interior marked point to the maps in \eqref{eq:images}.

We describe the perturbations with $J$ fixed. Use an open patch in
the disk interior whose closure meets an unmarked boundary arc away
from the punctures, and a relatively compact target neighbourhood
of $L'$. Every solution visits this product on an interior open set
by continuity at the arc. Take a countable dense family of smooth
test Hamiltonians $B_k$ supported in this product, using a countable
exhaustion by compact subsets. With fixed auxiliary norms and
zero extensions, put
\[
 G_{q,\sigma,t}(x)=q(1-q)\sum_{k\ge1}
       \frac{2^{-k}b_k}{1+\|B_k\|_{C^k}}\,B_k(\sigma,t,x),
                  \qquad b\in\ell^2 .
\]
The series converges in every fixed smooth norm. A sufficiently
small ball of coefficients gives \eqref{eq:allowance}.

Use $W^{1,p}$ maps, $p>2$, with the Lagrangian boundary condition
and an $L^p$ equation. At $0<q<1$, the parameter variations contain the
span of the individual tests up to nonzero scalar multiples.
An annihilator of these variations annihilates all smooth local tests
by density and continuity. Such tests can prescribe arbitrary vector
values along a small interior patch of the graph since the functions
depend on the domain point.
For the universal equation together with fixed point evaluations,
an annihilator of the linearization has an equation component in
$L^{p/(p-1)}$. The variations force it to vanish on an open patch
away from the marked points. Elliptic regularity and adjoint unique
continuation on the punctured interior imply vanishing almost
everywhere. Variations of the map at the distinct fixed marks,
tangent to $L'$ at the boundary, then kill the remaining evaluation
covectors. This is the localized transversality argument of
\cite{FHS,MS} applied to domain-dependent perturbations. For the
local similarity principle see \cite[Theorem~2.78]{WendlCurves}.
Compare \cite[\S8c]{AbSe} for localized variations of the almost
complex structure and \cite[Theorems~3.7 and 4.4]{Zehmisch} for
jet constraints on somewhere injective curves. Here the free
variations of the Hamiltonian on the graph permit us to keep the
split structure fixed, even for a constant map.

For fixed parameters, appending the evaluations at fixed marks to
the linearized disk operator preserves the Fredholm property.
Its image is closed and has finite codimension. The annihilator
argument shows that the coefficient variations span the quotient
by this image. Choose finitely many coefficient directions spanning
that quotient. The resulting augmented operator is surjective with
finite-dimensional kernel. Restriction to a closed complement of
the kernel gives a bounded right inverse, which also serves for the
full universal linearization.

For a variable interior mark $z$, choose local smooth domain
diffeomorphisms $\theta_z$ taking a fixed $z_0$ to $z$ and equal
to the identity near the boundary. Use $u\circ\theta_z$ as the
unknown and pull back the equation. The coefficients now depend
smoothly on $z$, while evaluation remains at $z_0$. This avoids
differentiating moving evaluation on $W^{1,p}$. For incidence
with \eqref{eq:images} take the fibre product with the indicated
smooth map, allowing its image to have self-intersections.
Apply Sard--Smale \cite{Smale} to the projection to the coefficient
ball separately in each such chart. Intersecting the residual sets
over countably many mark charts, relative classes and incidence
maps gives one perturbation with all the required regularity
properties.

\subsection{Compactness and the sphere exclusion}\label{sec:bubbles}
All solutions have image in a common compact set. In fact, above
the projections of the target supports and $L'$, each far-out
projection is holomorphic, after conjugation in the first factor.
The maximum principle for $\log r_i$ gives the assertion.

We use the graph construction of Gromov \cite{Gromov}. For
Hamiltonian connections on a disk compare
\cite[\S5.1, (30)--(32)]{AkveldSalamon}. To apply disk
compactness with fixed geometric data, consider the
graphs $z\mapsto(q,z,u(z))$ in $\C\times\C\times P$, with boundary
on $\R\times\partial\D\times L'$. Use the ordinary complex structure
on the parameter line, $J$ vertically, and on the two strip
directions define
\[
 \widetilde J\partial_\sigma=\partial_t+X_F,\qquad
 \widetilde J\partial_t=-\partial_\sigma-JX_F .
\]
Extend the dependence on $q$ by its real part and extend the smooth
forcing across the boundary of the disk, using zero near the two
punctures. These formulas define one almost complex structure near
the compact range, with holomorphic projection to each base factor.
The graph equation is exactly \eqref{eq:disk}. The boundary
condition is totally real by projection and the Lagrangian condition
on $L'$. A sufficiently large multiple of the sum of the standard
area forms on the base, plus $\Omega$, tames $\widetilde J$ there.
The graph areas in this form are constant in the zero class.

Apply unmarked Gromov compactness for disks with totally real
boundary \cite[Theorem~1.1]{FZ}. For the marked formulation in
the compact Lagrangian case see also \cite[\S4]{Frauenfelder}.
The parameter is constant on the limit. The total degree of the
projection to $\D$ is one. Each nonconstant disk projection is a
proper holomorphic self-map of $\D$ of positive degree, and each
sphere projects to a point. Hence a unique disk component projects
by an automorphism. Parametrize this principal component by the
identity. All other components are vertical and satisfy the
unperturbed equation. Preservation of the relative
class and \eqref{eq:identity} give, for the principal solution
$u_0$ and the areas $A_b$ of the nonconstant vertical components,
\begin{equation}\label{eq:accounting}
     \int_\D u_0^*\Omega=-\sum_b A_b,\qquad
     E_J(u_0)+\sum_b A_b\le ql+\epsilon<A .
\end{equation}
By Lemma~\ref{lem:shell} no nonconstant disk bubble is possible.
The boundary constraint can now be recovered from the images.
Along a convergent subsequence $q_j\to q$, each graph contains
$(q_j,\zeta,p_*)$. Hausdorff convergence of images
\cite[\S4.2]{FZ} puts $(q,\zeta,p_*)$ in the limiting image.
A nonconstant vertical sphere misses $L'$ in the target $P$ by
the factor maximum principle. If the point lies on a constant
component, follow the path of nodes towards the principal disk.
Every intervening constant component transmits the same point,
and the first nonconstant component must be the principal disk.
Its identity projection gives $u_0(\zeta)=p_*$.

At $q=0$ both terms in \eqref{eq:forcing} vanish, so
\eqref{eq:identity} sharpens the energy bound in
\eqref{eq:accounting} to zero. At $q=1$ the plateau argument
excludes the principal solution. It remains to consider $0<q<1$.

Let $m$ be the sum of the Chern numbers of all sphere components.
By Section~\ref{sec:spheres}, $m\ge0$. If $m>0$, then
$\mu([u_0])=-2m$ by additivity of the Maslov index. The moduli space
of the underlying constrained principal disk, before any nodal
marks are added, has dimension $1-2m<0$ by \eqref{eq:index}. It is
empty for the chosen perturbation.

If $m=0$ and a sphere is nonconstant, the first nonconstant sphere
along a branch has its nodal value in a map of \eqref{eq:images}.
Intervening constant components transmit the same value. A boundary
attachment is impossible since these images miss $L'$. At an
interior attachment the principal moduli space with one free mark
has dimension $1+2=3$. The transverse fibre product with any map
of \eqref{eq:images} has dimension at most
\[
                           3+8-12=-1 .
\]
Hence this case is impossible as well. This count uses the two
six-dimensional factors and requires no regularity of multiple
covers in the product.

The unmarked stable tree now consists of the principal disk alone.
Indeed, a nontrivial tree would have a constant leaf, contrary to
stability. Gromov convergence thus gives smooth convergence on the
closed disk after reparametrization. The disk projections of the
reparametrized graphs are the reparametrizing automorphisms
themselves. They converge smoothly to the disk projection of the
principal component, an automorphism. Their inverses converge
smoothly as well. Composing with these inverses gives smooth
convergence in the original parametrization.

The constrained solutions in the zero class therefore form a
compact one-manifold with just one boundary point, the constant
disk at $q=0$. This contradicts the parity of the boundary of a
compact one-manifold. Hence no displacer of $L'$ has length less
than $A$. By \eqref{eq:invariance}, $e_P(L_D)\ge |D|$, proving
Lemma~\ref{lem:disk}.

\section*{AI usage}\label{sec:ai}
OpenAI Codex agents participated in the mathematical investigation
and drafted this manuscript, including its proofs, figures and
bibliography. The researcher directing the project selected the
four-edge reduction for separate treatment. The agents' work included
deriving and checking the endpoint estimates, examining the equality case in the displacement
argument, and developing the finite-cover example. They also compared
the construction with the literature on Legendrian suspensions and
Lagrangian tetragons. The expanded literature review used electronic
copies of the articles and preprints, together with publisher and
Crossref records for bibliographic data.

Separate readings by AI agents addressed the signs in the energy
identity, the index and incidence counts for sphere bubbles, the
lifting of a motion through a finite cover, and the hypotheses of
the cited results. A further adversarial reading led to the
single-motion example on the Hopf sphere and to the details on
localization, regularity and compactness in Appendix~\ref{sec:analytic}.
Computational checks covered finite examples of the endpoint
inequalities, the signs of the Hopf shifts and the face labels
in \eqref{eq:short-test}. Independent mathematical review of
the manuscript, in particular of Appendix~\ref{sec:analytic}, is pending.
Problem~\ref{prob:selection} remains open.

\end{document}